\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.72in,headheight=15pt,
            headsep=17pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,booktabs,fancyhdr,needspace}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{tikz}
\usepackage{enumitem}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{1E4058}
\definecolor{teal}{HTML}{00675E}
\definecolor{rust}{HTML}{934622}
\IfFileExists{tectonic-format-latex.tex}
  {\PassOptionsToPackage{backend=bibtex}{biblatex}}
  {\PassOptionsToPackage{backend=biber}{biblatex}}
\usepackage[style=numeric,sorting=nyt,doi=false,maxbibnames=9,giveninits=true]{biblatex}
\DeclareFieldFormat{postnote}{#1}
\DeclareFieldFormat[article,book,inproceedings,incollection,misc,online,unpublished]{title}{%
  \iffieldundef{doi}
    {\iffieldundef{url}{\mkbibemph{#1}}{\href{\thefield{url}}{\mkbibemph{#1}}}}
    {\href{https://doi.org/\thefield{doi}}{\mkbibemph{#1}}}}
\DeclareFieldFormat{url}{\iffieldundef{doi}{}{\href{#1}{Author's version}}}
\DeclareFieldFormat{eprint:arxiv}{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\DeclareFieldFormat{journaltitle}{#1\isdot}
\DeclareFieldFormat[article]{volume}{\mkbibbold{#1}}
\DeclareFieldFormat[article]{eid}{Art.~#1}
\renewbibmacro*{in:}{\ifentrytype{article}{}{\printtext{\bibstring{in}\intitlepunct}}}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Uniform signs in inverses of trailing submatrices of the symmetric group character table},
 pdfauthor={Nicholas Coleman and Dmitrii V. Pasechnik},
 pdfkeywords={symmetric group, character table, Kostka numbers, Schur positivity, Smith normal form}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\lii}[1]{\lambda^{(#1)}}
\newcommand{\mii}[1]{\mu^{(#1)}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\parnt}{\operatorname{par}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ind}{Ind}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Uniform signs in inverses of trailing submatrices\\[3pt]of the character tables of the symmetric groups\par}
\vspace{7pt}
{\large \href{mailto:ncole.gresearch@gmail.com}{Nicholas Coleman}\footnote{SelfAdjoint LLC}
 \qquad \href{mailto:dima@pasechnik.info}{Dmitrii V. Pasechnik}\footnote{Northwestern University, Evanston IL, USA. Support by OpenAI in form of an Academic Researcher ChatGPT licence is gratefully acknowledged.}
 \par
 and \href{https://openai.com/index/gpt-6-astra/}{GPT-6 Astra model, OpenAI}}
\end{center}

\begin{abstract}
We order the rows and columns of the character table of $S_n$ so that
every nonempty trailing square submatrix is invertible. After one or more
deletions, all nonzero entries of the inverse have sign $(-1)^{n-k+1}$,
where $k$ counts the cycles in the last class deleted. The column paired
with $\lambda$ is the cyclic predecessor of $\lambda'$ in colexicographic
order at fixed length. An LU factorization and a tableau count
for truncated power sums give an explicit formula for the inverse entries.
\end{abstract}
\vspace{-13pt}
\section{Introduction and the results}\label{sec:intro}

In the character table of the symmetric group $S_n$ on $\{1,\ldots,n\}$,
delete the trivial character and the identity class. For $n\ge2$ the
remaining matrix has an entrywise nonpositive inverse. Can we delete
one row and one column at a time so that at each step the nonzero
entries of the inverse share a sign?

A partition $\lambda\vdash n$ is a weakly decreasing
list of positive integers with sum $|\lambda|=n$ and length
$\ell(\lambda)$. Its conjugate $\lambda'$ has parts
$\lambda'_j=\#\{i:\lambda_i\ge j\}$. Exponents indicate repetitions
\cite[I, \S1]{Macdonald}. Write $\chi^\lambda(\mu)$ for the value
of the irreducible complex character of $S_n$ labelled by $\lambda$
on permutations of cycle type $\mu$, including the fixed points as
parts of size one \cite[\S2.1]{JK}.

The following row and column orders give the required sign property at every step.

\smallskip
\noindent\textbf{Rows.}\quad
Delete all ones from each $\lambda$. Sort the nonempty words
lexicographically over $n\prec n-1\prec\cdots\prec2$, placing each
word before its extensions. Put the empty word last. Restore the
ones to obtain $\lii1,\ldots,\lii N$, where $N=p(n)$ counts the
partitions of $n$.

\smallskip
\noindent\textbf{Columns.}\quad
In the set of partitions of $n$ of length $k$, compare the reversed
lists of parts in increasing lexicographic order. Let $C_{n,k}$ send
each partition to its predecessor in this \emph{colexicographic order},
sending the first to the last. Pair row $\lambda$ with
\[
    \Phi_n(\lambda)=C_{n,\lambda_1}(\lambda').
\]
Since $\ell(\lambda')=\lambda_1$, this is a bijection. Put
$\mii i=\Phi_n(\lii i)$, $T_{ij}=\chi^{\lii i}(\mii j)$, and let
$T_t$ be the matrix left after deleting the first $t$ rows and the
first $t$ columns of $T$.

\begin{theorem}[Uniform signs]\label{thm:sign}
For $0\le t<N$ the matrix $T_t$ is nonsingular. If $1\le t<N$ and
$k=\ell(\mii t)$, then
\[
                    (-1)^{n-k+1}T_t^{-1}\ge0
                    \qquad\text{entrywise}.
\]
\end{theorem}

The sign is determined by the \emph{last deleted} class. Rows with
first part $k$ occur consecutively, paired with all classes having
$k$ cycles. We call these pairs the $k$-block. The blocks occur for
$k=n,n-1,\ldots,1$. Thus the sign changes on deleting the first pair
of a new block and persists until that block is exhausted. The full
inverse $T_0^{-1}$ has both signs for $n\ge2$.

\begin{example}\label{ex:four}
For $S_4$ the two orders give the following character table $T$ and inverses $T_t^{-1}$.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrr}
       &1^4&2\,1^2&2^2&3\,1&4\\ \hline
 4     &1& 1& 1& 1& 1\\
 3\,1  &3& 1&-1& 0&-1\\
 2\,1^2&3&-1&-1& 0& 1\\
 2^2   &2& 0& 2&-1& 0\\
 1^4   &1&-1& 1& 1&-1
\end{array}
\quad
T_1^{-1}=-\tfrac12
 \begin{pmatrix}
  1&2&1&1\\
  1&1&0&0\\
  2&2&2&0\\
  2&1&1&1
 \end{pmatrix},
\quad
\begin{aligned}
 T_2^{-1}&=\tfrac12
  \begin{pmatrix}1&1&1\\2&0&2\\3&1&1\end{pmatrix},\\[3pt]
 T_3^{-1}&=-\begin{pmatrix}1&0\\1&1\end{pmatrix},
 \qquad T_4^{-1}=(-1).
\end{aligned}
\]
The table headings omit parentheses and commas. The signs for $t=1,2,3,4$ are $-,+,-,-$.
Both of the last two deletions remove a class with two cycles.
For $S_7$ the corresponding sequence, grouped by the cycle count,
is
\[
  -\ \big|\ +\ \big|\ {-}\,{-}\ \big|\
  {+}\,{+}\,{+}\ \big|\ {-}\,{-}\,{-}\,{-}\ \big|\ {+}\,{+}\,{+}.
\]
\end{example}

\paragraph{The first deletion.}
Let $m_a(\mu)$ be the number of parts of $\mu$ equal to $a$, and set
\begin{equation}\label{eq:abz}
 a_\mu=\prod_{a\ge1}m_a(\mu)!,\qquad
 b_\mu=\prod_{a\ge1}a^{m_a(\mu)},\qquad z_\mu=a_\mu b_\mu .
\end{equation}
The permutations commuting with one of type $\mu$ form its
centralizer, of order $z_\mu$. They permute cycles of equal length
and rotate each cycle independently \cite[I, \S7]{Macdonald}.
Column orthogonality \cite[Lecture~2]{FH} gives
\begin{equation}\label{eq:orth}
     T\tr T=Z,\qquad T^{-1}=Z^{-1}T\tr,\qquad
     Z=\diag(z_{\mii1},\ldots,z_{\mii N}).
\end{equation}
We use the fact that every permutation is conjugate to its inverse,
so the characters are real. The inverse has class labels on its
rows and character labels on its columns.

The first pair is $((n),(1^n))$. If $n\ge2$, then for the surviving
labels
\begin{equation}\label{eq:first}
 (T_1^{-1})_{\mu,\lambda}
 =\frac{\chi^\lambda(\mu)-\chi^\lambda(1^n)}{z_\mu}\le0 .
\end{equation}
Indeed, multiply the proposed inverse by $T_1$. The summand of the
trivial character vanishes, so we can sum over \emph{all} characters.
The first term gives the identity by \eqref{eq:orth}, and the second
vanishes by orthogonality with the deleted column. The inequality
follows since the trace of a finite-order matrix is a sum of roots
of unity, here real in total and at most the dimension.

\paragraph{The problem after several deletions.}
For the first deletion we subtracted the identity column from each
surviving column. More generally we seek a correction by deleted
columns that makes the entries in all deleted rows vanish. The
corrected columns, restricted to the surviving rows, give the rows of
the inverse after transposition and division by the corresponding
centralizer orders. The question is why all the corrections produce
the same sign.

The characteristic map identifies functions $S_n\to\Q$ constant on
conjugacy classes with symmetric functions of degree $n$ over $\Q$.
It sends irreducible characters to Schur functions
\cite[I, (7.2)--(7.8)]{Macdonald}. Removing a whole block amounts
to discarding products with a prescribed number of elementary
symmetric factors. A tableau count gives the sign in this case.
Inside a block we also need differences of two such products.
A rooted tree specifies the two products, and monotonicity of
Kostka numbers gives the sign of the difference.

\paragraph{Related determinants.}
The determinant of the character table and the determinant obtained
by restricting both indices to partitions with at most a given number
of parts are recorded by Krattenthaler \cite[Thms.~64--65]{Kratt}.
Bessenrodt and Olsson \cite[Thms.~3.1 and 3.3]{BO} compute determinants
for initial and final segments of a common ordering of the row and
column partitions. They also obtain a Smith form for one of these
families. Our row and column sets can differ even at the first deletion.
Our pairing controls the individual entries of the inverse, even at
cuts strictly inside a block. We also reduce each $T_t$ by invertible
integer row and column operations to a diagonal matrix with entries
$a_\mu$ indexed by the surviving classes. We use the
convention \eqref{eq:abz} throughout, which interchanges the letters
$a$ and $b$ used in \cite{BO}.

\paragraph{History of the proof.}
In 2011 the 2nd author conjectured that for every $n$ there are row and
column orders with the uniform sign property. In October 2026 the 1st author
found the orders given above. At that stage the evidence for them was
purely numerical. With the help of GPT-6, the 2nd author found the proof of
Theorem~\ref{thm:sign} by adapting an LU-based method developed in
2012 jointly with Akihiro Munemasa and Hajime Tanaka \cite{MPT}.

\paragraph{Connection with association schemes.}
In \cite{MPT} the analogous sign problem was studied for the
eigenmatrices of classical $P$- and $Q$-polynomial association schemes.
The underlying commutative algebras are the Bose--Mesner algebras of
these schemes. For the Hamming and Johnson schemes, for instance, the
natural orderings and explicit polynomial formulas for the eigenvalues
make the LU factorization simpler. In both settings, multiplying the
corresponding trailing blocks of the two LU factors gives the desired
inverse up to transposition and diagonal scaling.

Here the commutative algebra is the center of the group algebra
$\mathbb C[S_n]$. In the regular representation the class sums give
the adjacency matrices of the conjugacy class scheme of $S_n$.
Let $\mathcal C_\mu$ be the conjugacy class of cycle type $\mu$.
The first eigenmatrix $P$ of this scheme satisfies
\begin{equation}\label{eq:scheme}
 P_{\lambda\mu}
    =\frac{|\mathcal C_\mu|}{\chi^\lambda(1^n)}\,\chi^\lambda(\mu).
\end{equation}
Thus $P$ differs from $T$ only by positive row and column scalings.
The inverses of corresponding trailing submatrices therefore have
the same entry signs, as we explain in Section~\ref{sec:scheme}.

\paragraph{Outline of the paper.}
In Section~\ref{sec:forest} we describe the pairing in terms of Young
diagrams and construct a rooted tree on the class labels in each block.
In Section~\ref{sec:trunc} we count tableaux to determine the signs of
the Schur coefficients of truncated power sums. Section~\ref{sec:factor}
uses the trees to construct an LU factorization $T=LU$ and shows how
to recover the trees from $U$. In Section~\ref{sec:inverse} we combine
this factorization with the tableau
count to prove Theorem~\ref{thm:sign} and give an explicit formula for
each entry of $T_t^{-1}$. Section~\ref{sec:consequences} gives formulas
for the inverse factors and the leading and trailing determinants,
establishes the integral diagonal form of $T_t$, and extends the sign
theorem to the conjugacy class scheme of $S_n$. Section~\ref{sec:checks}
describes our computational checks.

\section{The pairing and its partition forest}\label{sec:forest}

\subsection{A step in colexicographic order}

Write $\cP(r,k)$ for the set of partitions of $r$ with at most $k$
parts, where $r\ge0$, $k\ge1$ and $\cP(0,k)=\{\varnothing\}$.
In comparisons we may pad these lists on the right with zeros.
For $r=qk+s$, $0\le s<k$, write
\[
             B(r,k)=((q+1)^s,q^{k-s}),
\]
discarding zeros. This is the \emph{balanced} partition, whose
padded parts differ by at most one. For example,
$B(7,2)=(4,3)$ and $B(3,5)=(1^3)$.

On padded lists the largest element of $\cP(r,k)$ in colex order
is $B(r,k)$. Indeed, the largest possible last coordinate is
$\lfloor r/k\rfloor$. Fixing it and repeating the argument on the
remaining coordinates gives precisely $B(r,k)$. The smallest element
is $(r)$ for $r>0$. Among partitions with \emph{exactly} $k$ parts
the extremes are $(n-k+1,1^{k-1})$ and $B(n,k)$.

For a partition $\lambda$, draw its Young diagram with $\lambda_i$
left-justified boxes in row $i$, counting rows from the top. A
\emph{hook} has the form $(k,1^{n-k})$ \cite[I, \S1]{Macdonald}.
The following rule computes the paired column without generating
any other partition.

\begin{prop}[Diagram rule]\label{prop:diagram}
Put $k=\lambda_1$ and $\alpha=\lambda'$. If $\lambda$ is a hook,
then $\Phi_n(\lambda)=B(n,k)$. Otherwise put
\[
 a=\alpha_2,\qquad t=\#\{i:\alpha_i\ge a\},\qquad s=\alpha_1-a+t .
\]
Keep the first $a-1$ columns of $\alpha$. Replace the hook
$(\alpha_1-a+1,1^{t-1})$ to their right by $B(s,t-1)$.
The resulting diagram is $\Phi_n(\lambda)$.
\end{prop}

\begin{proof}
The conjugate of a hook is the first element in its fixed-length
colex list, so its cyclic predecessor is the last. Otherwise
$a\ge2$ and $\alpha_2=\cdots=\alpha_t=a$. A predecessor must have
a smaller part at the largest index where it differs from $\alpha$.
That index cannot be $1$ since the sum is fixed. It cannot lie
between $2$ and $t-1$ since the next part would still be $a$.
At index $t$ a decrease by one is possible, since
$\alpha_{t+1}<a$ with the convention $\alpha_{k+1}=0$.

For the immediate predecessor, keep all entries after $t$, decrease
$\alpha_t$ to $a-1$, and take the largest possible colex prefix of
length $t-1$. Its sum must be
\[
 \alpha_1+(t-2)a+1=(t-1)(a-1)+s.
\]
The balanced prefix of this sum is obtained by adding $a-1$ to
every part of $B(s,t-1)$. It satisfies the required lower bound
$a-1$ on its smallest part. This proves both that the decrease is
possible and that no intervening list was skipped.
\end{proof}

For instance, the colex list of partitions of $10$ into three parts is
\[
 (8,1,1),\ (7,2,1),\ (6,3,1),\ (5,4,1),\
 (6,2,2),\ (5,3,2),\ (4,4,2),\ (4,3,3).
\]
For $\lambda=(3,3,1^4)$ we have $\alpha=(6,2,2)$, so the paired
class is $(5,4,1)$. The diagrams show the fixed column in grey.
\begin{center}
\begin{tikzpicture}[x=.46cm,y=-.46cm]
 \foreach \dx/\rows/\lab in {0/{6,2,2}/{(6,2,2)},12/{5,4,1}/{(5,4,1)}}{
   \begin{scope}[shift={(\dx,0)}]
   \foreach \w [count=\i from 0] in \rows{
     \foreach \x in {1,...,\w}{
      \ifnum\x=1 \def\fillcol{black!15}
      \else\ifnum\dx=0 \def\fillcol{ink!13}\else\def\fillcol{teal!16}\fi\fi
      \draw[ink,fill=\fillcol] (\x-1,\i) rectangle ++(1,1);
     }}
   \end{scope}}
 \draw[-{Stealth[length=2.3mm]},thick,ink] (6.65,1.45) -- (11.35,1.45)
       node[midway,above=2pt,font=\small] {balance $7$ boxes};
 \node[below=2pt] at (3,3) {$\lambda'=(6,2,2)$};
 \node[below=2pt] at (14.5,3) {$\Phi_{10}(\lambda)=(5,4,1)$};
\end{tikzpicture}
\end{center}

\paragraph{Recovering the row.}
Given a class $\mu$ of length $k$, take its cyclic successor and
conjugate. Equivalently, if $\mu=B(n,k)$, return $(k,1^{n-k})$.
Otherwise put
\[
 u=\max\{j:\mu_1-\mu_j\le1\},\qquad b=\mu_{u+1},\qquad
 s=\sum_{i=1}^u(\mu_i-b).
\]
Here $u<k$. The part of the diagram to the right of the first $b$
columns is balanced, has $u$ rows, and contains at least $u+1$
boxes since $\mu_1-b\ge2$. Replace it by $(s-u,1^u)$ and conjugate.
In symbols,
\[
 \Phi_n^{-1}(\mu)=
 \bigl(b+s-u,(b+1)^u,\mu_{u+2},\ldots,\mu_k\bigr)' .
\]
Indeed, in Proposition~\ref{prop:diagram} the first $t-1$ rows of
the output differ by at most one, but the first and the $t$-th
differ by at least two since $s\ge t$. Thus the inverse finds
$u=t-1$ and $b=a-1$.

\paragraph{The two ordering operations.}
Hindenburg's fixed-length partition generator, given as Algorithm~H
in \cite[\S7.2.1.4, p.~38]{Knuth}, runs in increasing colex order
\cite{Maple,Peelle}. The pairing reverses one step of this generator
and includes the wraparound. To compare two columns in the table,
apply $\Phi_n^{-1}$ to each and compare the resulting row words.
In particular, the column order within a block need not be colex.
The row comparison is the multiset version of subset-lex order
\cite[\S\S1--2]{Arndt} on the descending alphabet of parts at least
two, with total weight at most $n$ and the empty word moved to the end.
One can generate it by visiting each nonempty word before its
extensions, trying the next admissible part in decreasing order.
For $n=6$ the words are
\[
 (6),\ (5),\ (4),\ (4,2),\ (3),\ (3,3),\ (3,2),\
 (2),\ (2,2),\ (2,2,2),\ \varnothing .
\]

\subsection{A common recursion for the two orders}\label{sec:lists}

A recursive description exhibits the structure inside each block.
For $\delta$ with at most $k$ parts let $L_k(\delta)$ add a column
of height $k$ on the left. Thus
\[
 L_k(\delta)=(\delta_1+1,\ldots,\delta_k+1),
 \qquad (L_k(\delta))'=(k,\delta'),
\]
with zero padding understood. In the $k$-block put $r=n-k$.
The row and column of a pair can be written uniquely as
\begin{equation}\label{eq:pair}
 \lambda=(k,\tau'),\qquad \lambda'=L_k(\tau),\qquad
 \mu=L_k(\delta),\qquad \delta,\tau\in\cP(r,k).
\end{equation}
Since $L_k$ preserves colex on padded lists, $\delta$ is the cyclic
predecessor of $\tau$ in $\cP(r,k)$.

Denote the local list of pairs $(\delta,\tau)$ in table order by
$\cO(r,k)$, writing the column parameter first. Let $\cR(r,k)$
mean this list with its first pair removed. For $r>0$ and
$1\le l\le r$ put $\kappa_l(r)=(r-l+1,1^{l-1})$.

\begin{lemma}\label{lem:list}
The list $\cO(0,k)$ consists of $(\varnothing,\varnothing)$.
For $r>0$, start with $(B(r,k),(r))$. For
$l=\min(r,k),\ldots,2$ in decreasing order append
\begin{enumerate}
\item the pair $(B(r,l-1),\kappa_l(r))$,
\item the pairs $(L_l(a),L_l(b))$ for $(a,b)$ in $\cR(r-l,l)$,
in their order there.
\end{enumerate}
Each coordinate lists every member of $\cP(r,k)$ once.
\end{lemma}

\begin{proof}
For $r=0$ the assertion is immediate. For $r>0$ the first row
completes $(k)$ by ones and hence has $\tau=(r)$. In each
remaining row the next nonunit part of $\lambda$ is
$l=\ell(\tau)$, taken in decreasing order. For each such $l$, write
$\tau=L_l(b)$, so that $\lambda=(k,l,b')$. The first completion
by ones gives $b=(r-l)$, interpreted as $\varnothing$ when $r=l$,
and $\tau=\kappa_l(r)$. The other completions follow the same
prefix rule on $b'$. This gives the second coordinate recursively.

For the first coordinate, consider the auxiliary colex order on
$\cP(r,k)$. Its length classes occur in \emph{increasing} order
because of the padded zeros. The predecessor of $(r)$ is $B(r,k)$
by wraparound. The first partition of length $l$ is $\kappa_l(r)$,
so its predecessor is the last of length $l-1$, namely $B(r,l-1)$.
Every other predecessor of a length-$l$ partition stays in that
length class. Removing a full column preserves the comparison and
gives exactly the predecessor operation on $\cP(r-l,l)$ without
its wraparound pair. This proves the recursion. Completeness follows
since the second coordinate exhausts the partitions without repetition
and the predecessor is a permutation.
\end{proof}

\subsection{The trees on the class labels}\label{sec:tree}

For partitions of equal size we say that $\nu$ \emph{dominates}
$\rho$, written $\nu\unrhd\rho$, if
$\sum_{i=1}^j\nu_i\ge\sum_{i=1}^j\rho_i$ for every $j\ge1$,
using zero padding \cite[I, \S1]{Macdonald}. The balanced partition
is the least element of $\cP(r,k)$ for dominance. In fact, if the
largest and smallest padded parts differ by at least two, moving
one box from a largest to a smallest part and sorting weakly decreases
every initial sum. Repeating terminates since the sum of the squares
of the parts decreases strictly.

We define a rooted tree on $\cP(r,k)$, with root $B(r,k)$.
If $r\le1$ or $k=1$, the tree has just one vertex. Otherwise let
$d=\min(r,k)$. Start with the chain, with arrows from parent to child,
\begin{equation}\label{eq:chain}
 B(r,d)\longrightarrow B(r,d-1)\longrightarrow\cdots
             \longrightarrow B(r,1).
\end{equation}
For each $2\le l\le d$, lift the tree on $\cP(r-l,l)$ by applying
$L_l$ to its vertices. Identify its root with the chain vertex
$B(r,l)$, using
\[
               L_l(B(r-l,l))=B(r,l).
\]
This attaches all partitions of length $l$ at exactly one vertex
of the chain. Thus the sets of vertices in the attached trees,
apart from the identified roots, are disjoint. Apply the final
lift $L_k$ in \eqref{eq:pair} to obtain a tree on the classes of
the $k$-block. The union over the blocks is our \emph{partition forest}.

\begin{lemma}\label{lem:parents}
Every parent precedes its children in table order, and every child
dominates its parent.
\end{lemma}
\begin{proof}
On the chain, $B(r,d)=B(r,k)$ occurs first. Each step of
Lemma~\ref{lem:list} visits the next chain vertex and then lists
the nonroot vertices of the tree attached to the preceding one.
This proves the order assertion by induction on $r$.
On a chain edge $B(r,l-1)$ dominates $B(r,l)$ by minimality of
the latter in $\cP(r,l)$. A common lift preserves dominance since it
adds $\min(j,l)$ to the first $j$ parts in total. This proves the
second assertion by the same induction.
\end{proof}

In particular the parent can be found from a label alone. Before
the final lift, a nonroot $\delta$ of length $l$ has parent
$B(r,l+1)$ if $\delta=B(r,l)$. Otherwise remove its first column,
find the parent in $\cP(r-l,l)$, and lift by $L_l$. The vertex
obtained by removing the column cannot be a root, by the displayed
identity for $B(r,l)$.

\begin{example}\label{ex:tree}
In Example~\ref{ex:four} the only edge joins positions $3$ and $4$.
Here is the $3$-block of $S_{10}$. The numbers in the tree are
local positions in the table. The root is $B(10,3)=(4,3,3)$.
\begin{center}
\begin{minipage}{.50\linewidth}
\centering\small
\begin{tabular}{@{}clll@{}}
\toprule
 & $\lambda$ & $\lambda'$ & $\mu$\\\midrule
1 & $(3,1^7)$        & $(8,1,1)$ & $(4,3,3)$\\
2 & $(3,3,1^4)$      & $(6,2,2)$ & $(5,4,1)$\\
3 & $(3,3,3,1)$      & $(4,3,3)$ & $(4,4,2)$\\
4 & $(3,3,2,1^2)$    & $(5,3,2)$ & $(6,2,2)$\\
5 & $(3,3,2,2)$      & $(4,4,2)$ & $(5,3,2)$\\
6 & $(3,2,1^5)$      & $(7,2,1)$ & $(8,1,1)$\\
7 & $(3,2,2,1^3)$    & $(6,3,1)$ & $(7,2,1)$\\
8 & $(3,2,2,2,1)$    & $(5,4,1)$ & $(6,3,1)$\\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}{.47\linewidth}
\centering
\begin{tikzpicture}[x=.99cm,y=1.33cm,
 v/.style={circle,draw=ink,minimum size=6.5mm,inner sep=0pt,font=\small},
 edge/.style={-{Stealth[length=1.7mm]},ink}]
 \node[v,fill=ink!15] (v1) at (2.25,2) {1};
 \node[v,fill=ink!15] (v2) at (1,1) {2};
 \node[v] (v3) at (3.5,1) {3};
 \foreach \i/\x in {6/0,7/1,8/2,4/3,5/4}
   \node[v] (v\i) at (\x,0) {\i};
 \foreach \i/\j in {1/2,1/3,2/6,2/7,2/8,3/4,3/5}
   \draw[edge] (v\i) -- (v\j);
\end{tikzpicture}
\end{minipage}
\end{center}
After the two shaded vertices have been deleted, the nearest
deleted ancestor of $6,7,8$ is $2$. For $3,4,5$ it is $1$.
Thus descendants of a vertex need not occupy consecutive positions.
\end{example}

\section{Truncating power sums in the elementary basis}\label{sec:trunc}

\subsection{Symmetric functions and characters}

We work in the graded ring $\Lambda$ of symmetric functions over
$\Q$, following Macdonald \cite[I, \S\S2--4]{Macdonald}. Its
degree-$n$ component $\Lambda_n$ consists of formal sums of
degree-$n$ monomials in $x_1,x_2,\ldots$ invariant under all finite
permutations of the variables. For $a\ge1$ put
\[
 e_a=\sum_{i_1<\cdots<i_a}x_{i_1}\cdots x_{i_a},\qquad
 h_a=\sum_{i_1\le\cdots\le i_a}x_{i_1}\cdots x_{i_a},\qquad
 p_a=\sum_i x_i^a .
\]
These are the elementary, complete homogeneous and power sum
symmetric functions. Set $e_0=h_0=1$ and $e_a=h_a=0$ for $a<0$.
For a partition $\nu$, subscripts on $e,h,p$ denote products over
its parts, for instance $e_\nu=\prod_i e_{\nu_i}$. The monomial
symmetric function $m_\nu$ is the sum of the distinct monomials
whose nonzero exponents, when sorted, give $\nu$. The Schur function
$s_\lambda$ is given by the Jacobi--Trudi determinant
\[
 s_\lambda=\det(h_{\lambda_i-i+j})_{1\le i,j\le\ell(\lambda)}
 \qquad\text{\cite[I, (3.4)]{Macdonald}}.
\]
Each of the five families indexed by partitions of $n$ is a basis
of $\Lambda_n$. We use $[s_\lambda]f$
for a coefficient in the Schur basis, with analogous notation for
other bases. We call $f$ \emph{Schur-positive} if its Schur
coefficients are nonnegative integers, allowing $f=0$.

The Hall inner product is the symmetric bilinear form for which the
Schur functions are orthonormal. Its other useful descriptions are
\begin{equation}\label{eq:hall}
 \ip{h_\nu}{m_\rho}=\delta_{\nu\rho},\qquad
 \ip{p_\mu}{p_\nu}=z_\mu\delta_{\mu\nu}
 \qquad\text{\cite[I, \S4]{Macdonald}},
\end{equation}
where $\delta$ is the Kronecker delta. The involution $\omega$ that
interchanges $h_a$ and $e_a$ is an isometry and satisfies
\begin{equation}\label{eq:omega}
 \omega s_\lambda=s_{\lambda'},\qquad
 \omega p_\mu=(-1)^{n-\ell(\mu)}p_\mu,\qquad
 \ip{\omega m_\rho}{e_\nu}=\delta_{\rho\nu}.
\end{equation}
The first two identities are the conjugation and power sum rules
\cite[I, \S2 and (3.8)]{Macdonald}. The last follows by applying
$\omega$ to both arguments in the first pairing of \eqref{eq:hall}.

In this notation the Frobenius character formula
\cite[I, (7.7)--(7.8)]{Macdonald} reads
\begin{equation}\label{eq:frob}
 p_\mu=\sum_{\lambda\vdash n}\chi^\lambda(\mu)s_\lambda .
\end{equation}
Thus column $i$ of $T$ is the Schur coefficient vector of
$p_{\mii i}$. For $f\in\Lambda_n$ we write
$f(\mu)=\ip{f}{p_\mu}$ for the value of the corresponding class
function. In particular $s_\lambda(\mu)=\chi^\lambda(\mu)$.
This convention distinguishes class values from specializations in
the variables $x_i$.

\subsection{Length and refinement}

We filter the elementary products by their number of factors. For
$0\le d\le n$ define the projection $\Pi_d$ on $\Lambda_n$ by
\[
 \Pi_d\left(\sum_{\nu\vdash n}c_\nu e_\nu\right)
       =\sum_{\substack{\nu\vdash n\\\ell(\nu)\le d}}c_\nu e_\nu .
\]
For example, $\Pi_2(e_4)=e_4$ and $\Pi_2(e_1^4)=0$.
Specializing to two variables would instead kill $e_4$ and retain
$e_1^4$. We need the following positivity property of the projection.

\begin{theorem}[Elementary truncation]\label{thm:trunc}
For every $\mu\vdash n$ and every integer $0\le d<n$,
\[
                       (-1)^{n-d}\Pi_d(p_\mu)
\]
is Schur-positive.
\end{theorem}

To see where the sign comes from, write
\[
 E(t)=\sum_{a\ge0}e_at^a=\prod_{i\ge1}(1+x_it),\qquad
 \frac{tE'(t)}{E(t)}=\sum_{m\ge1}(-1)^{m-1}p_m t^m .
\]
These are formal power series identities \cite[I, (2.10$'$)]{Macdonald}.
A \emph{composition} of $m$ is an ordered list of positive integers
summing to $m$. Expanding $1/E(t)$ in powers of $1-E(t)$ and
taking the coefficient of $t^m$ gives
\begin{equation}\label{eq:newton}
 p_m=\sum_{u=1}^m(-1)^{m-u}
 \sum_{\substack{a_1+\cdots+a_u=m\\a_i\ge1}}
           a_1 e_{a_1}\cdots e_{a_u}.
\end{equation}
Indeed, $tE'(t)$ supplies the first factor and its weight $a_1$.
The other $u-1$ factors supply the sign $(-1)^{u-1}$ before
division by $(-1)^{m-1}$. By symmetry of the ordered sum one may
replace $a_1$ by the average $m/u$. Keeping $a_1$ will let us
count choices of a mark.

Say that $\nu$ \emph{refines} $\mu$ if its parts can be grouped
into lists with sums $\mu_1,\ldots,\mu_{\ell(\mu)}$.
Multiplying \eqref{eq:newton} over the parts of $\mu$ gives
\begin{equation}\label{eq:coeff}
 c_{\nu\mu}:=[e_\nu]p_\mu
       =(-1)^{n-\ell(\nu)}\,w_{\nu\mu},\qquad
              w_{\nu\mu}\in\Z_{\ge0}.
\end{equation}
All terms giving $e_\nu$ have the same total number of factors,
so their signs agree. A nonzero coefficient requires refinement.
In particular $\ell(\nu)\ge\ell(\mu)$, and equality forces
$\nu=\mu$. The unsplit terms give
\begin{equation}\label{eq:diagonal}
                  c_{\mu\mu}=(-1)^{n-\ell(\mu)}b_\mu .
\end{equation}
Although the signs in \eqref{eq:coeff} alternate by length, the
terms retained by $\Pi_d$ need not have the same sign.

\subsection{A tableau count for the alternating sum}

A \emph{standard Young tableau} of shape $\lambda\vdash n$ fills the
boxes of $\lambda$ with $1,\ldots,n$ once each, increasingly from
left to right and from top to bottom \cite[I, \S1]{Macdonald}.
A \emph{descent} is a position $i<n$ for which $i+1$ lies in a
lower row than $i$ \cite[\S7.19]{StanleyEC2}. A composition
$(a_1,\ldots,a_u)$ divides the labels into consecutive intervals of these
sizes. Its \emph{cuts} are the sums $a_1+\cdots+a_j$ for $1\le j<u$.

\begin{lemma}\label{lem:cuts}
The coefficient $[s_\lambda]e_{a_1}\cdots e_{a_u}$ counts standard
tableaux of shape $\lambda$ in which every position that is not a
cut is a descent.
\end{lemma}
\begin{proof}
The vertical-strip Pieri rule \cite[I, (5.17)]{Macdonald} counts
chains of diagrams from the empty diagram to $\lambda$ which add
$a_j$ boxes at step $j$, no two in the same row. Fill the new boxes
at that step with the next $a_j$ labels in order from top to bottom.
The entries increase along each row since the new boxes are at the
right ends of rows. They increase down columns since boxes above
a new box were added earlier or occur earlier in the same step.
Every pair of successive labels within a step gives a descent.
Conversely, the initial segments of a standard tableau are diagrams,
and consecutive descents force the labels of each interval into
strictly increasing row numbers. The cuts therefore recover exactly
the original chain and the filling is forced.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trunc}]
Fix a standard tableau $A$ of shape $\lambda$. Divide $1,\ldots,n$
into consecutive blocks of lengths $\mu_1,\ldots,\mu_s$, where
$s=\ell(\mu)$. Positions between blocks are compulsory cuts.
Let $D$ consist of the descents of $A$ internal to the blocks, and
put $X=|D|$.

Choose the positions $U$ that are to remain \emph{uncut}.
By Lemma~\ref{lem:cuts} the admissible choices are precisely
$U\subseteq D$. There are $n-|U|$ elementary factors, with sign
$(-1)^{|U|}$ in \eqref{eq:newton}. Set $M=n-d\ge1$. Truncation
keeps exactly the choices with $|U|\ge M$. If $X<M$, this tableau
contributes zero, so suppose $X\ge M$.

In each block, mark one label in the first interval of the chosen
composition. The number of choices is the first part of that
composition, precisely the weight in \eqref{eq:newton}. To sum over
$U$, fix the marks first. A mark on the $(h_i+1)$-st label of block
$i$ requires that the first $h_i$ internal positions be uncut.
Let $H$ be the union of these initial segments. We call such a
union \emph{admissible} if $H\subseteq D$. Each admissible $H$
determines the marks uniquely. The contribution of the fixed marks after multiplication
by $(-1)^M$ is
\begin{equation}\label{eq:marks}
 \sum_{\substack{H\subseteq U\subseteq D\\ |U|\ge M}}
        (-1)^{|U|-M}
 =
 \begin{cases}
 \displaystyle\binom{X-|H|-1}{M-|H|-1},&H\ne D,\\[5pt]
 (-1)^{X-M},&H=D .
 \end{cases}
\end{equation}
As usual a binomial coefficient is zero when the lower index is
negative or exceeds the upper one. For $H\ne D$, distinguish a
position $v\in D\setminus H$ and toggle its membership in $U$.
The two choices cancel unless $|U|=M$ and $v\in U$, when removing
$v$ would violate the cutoff. The unpaired choices have positive
sign and give the binomial coefficient. For $H=D$ only $U=D$
is possible.

There is at most one exceptional choice $H=D$. It occurs precisely
when the internal descents in each block form an initial segment.
Its contribution is at worst $-1$. Marking the first label of
every block always gives $H=\varnothing$, with contribution
$\binom{X-1}{M-1}\ge1$. These choices are distinct since $X\ge1$.
Thus the total contribution of each tableau is a nonnegative integer.
Summing over $A$ proves the theorem.
\end{proof}

\begin{example}\label{ex:marks}
Take $\mu=(3,2)$ and the tableau
$\begin{smallmatrix}1&4\\2&5\\3&\end{smallmatrix}$.
All three internal positions $1,2,4$ are descents. For $d=3$
we have $M=2$. The empty $H$ contributes $2$, the two possible
singletons $\{1\}$ and $\{4\}$ contribute $1$ each, and
$\{1,2\}$ and $\{1,4\}$ contribute zero. The singleton $\{2\}$ is
inadmissible since a mark at $3$ also requires position $1$ to be
uncut. The full set contributes $-1$, leaving $3$ for this tableau.
\end{example}

\subsection{The symmetric weights}\label{sec:weights}

There is a second form of the count in which only the number of
descents in each block matters. For $0\le x<m$ put
\[
 Q_{m,x}(z)=\sum_{j=0}^x\frac{m}{m-j}\binom{x}{j}z^j .
\]
For a tableau $A$, let $x_i$ count the internal descents in block
$i$ and put $Q_A=\prod_i Q_{\mu_i,x_i}$. Using the weight $m/u$
in place of $a_1$ in \eqref{eq:newton}, we obtain
\begin{equation}\label{eq:average}
 [s_\lambda](-1)^M\Pi_d(p_\mu)
 =\sum_{A}\sum_{j\ge M}(-1)^{j-M}[z^j]Q_A(z),
 \qquad M=n-d,
\end{equation}
where $A$ ranges over standard tableaux of shape $\lambda$.
Indeed, leaving $j$ of $x$ internal descents uncut in a block
of size $m$ gives $\binom{x}{j}$ choices and $m-j$ factors.
The two weightings agree after summing over all tableaux. The
contribution of a particular tableau in \eqref{eq:average} can
be rational.

\Needspace{5\baselineskip}
\begin{prop}\label{prop:poly}
We have $Q_{m,x}(0)=1$ and $Q_{m,x}(-1)=(-1)^x/\binom{m-1}{x}$.
For every product $Q$ of the polynomials $Q_{m,x}$, the quotient
$\bigl(Q(z)-Q(-1)\bigr)/(1+z)$ has nonnegative coefficients.
\end{prop}
\begin{proof}
For a set $D$ of $x$ positions in a single block of length $m$,
form $P_D(z)$ by assigning to each $U\subseteq D$ the monomial
$z^{|U|}$ times the number of possible marks. We claim that
$Q_{m,x}$ is the uniform average of $P_D$ over these $D$.
To compute a coefficient choose $D$ uniformly, then a uniform
$j$-subset $U$ of $D$. The resulting $U$ is uniform among all
$j$-subsets of the $m-1$ positions. Thus it gives a uniform
composition of $m$ into $m-j$ parts, whose expected first part
is $m/(m-j)$ by symmetry. This proves the claim.

At $z=-1$ the contributions for a fixed mark cancel in pairs by
toggling any position of $D$ outside the required initial segment.
A mark therefore contributes only if its segment is exactly $D$.
This happens for just one of the $\binom{m-1}{x}$ sets $D$, and
then the surviving sign is $(-1)^x$.
The constant coefficient is immediate. For several blocks take
the averages independently. The cancellation in \eqref{eq:marks}
works for arbitrary sets of internal positions, so every alternating
tail of the product starting at $M\ge1$ is nonnegative. For any
polynomial $Q$, putting $B=(Q-Q(-1))/(1+z)$ gives
\[
 [z^{M-1}]B=\sum_{j\ge M}(-1)^{j-M}[z^j]Q
\]
by cancellation of consecutive coefficients of $B$. This proves
the assertion.
\end{proof}

\begin{remark}
Multiplicative closure also holds in greater generality. For $i=1,2$
suppose $Q_i\in\mathbb R[z]$ satisfies $Q_i(0)=1$, $|a_i|\le1$ for
$a_i=Q_i(-1)$, and $B_i=(Q_i-a_i)/(1+z)$ has nonnegative
coefficients. Write $C_i=B_i-B_i(0)$. Since $B_i(0)=1-a_i$,
\[
 \frac{Q_1Q_2-a_1a_2}{1+z}
    =1-a_1a_2+C_1+C_2+C_1C_2+zB_1B_2 .
\]
Every term on the right has nonnegative coefficients. Thus $Q_1Q_2$
satisfies the same three conditions.
\end{remark}

\section{An LU factorization of the character table}\label{sec:factor}

\subsection{Kostka numbers and the effect of a full column}

A \emph{semistandard tableau} has positive integer entries, weakly
increasing in rows and strictly increasing down columns. Its weight
$\nu$ records $\nu_i$ occurrences of $i$. The Kostka number
$K_{\alpha,\nu}$ is the number of such tableaux of shape $\alpha$
and weight $\nu$. For partition weights this is $[m_\nu]s_\alpha$
\cite[I, (6.4)]{Macdonald}. We use $K_{\varnothing,\varnothing}=1$.
By \eqref{eq:hall} and \eqref{eq:omega},
\begin{equation}\label{eq:kostka}
 [s_\lambda]e_\nu=\ip{s_{\lambda'}}{h_\nu}=K_{\lambda',\nu}.
\end{equation}
In particular $K_{\alpha,\nu}=0$ if $\ell(\alpha)>\ell(\nu)$,
since the first column would require more distinct entries than
are available.

Two elementary counts explain the choice of the recursion. For
$\alpha,\beta\in\cP(r,l)$ we have
\begin{equation}\label{eq:column}
 K_{L_l(\alpha),L_l(\beta)}=K_{\alpha,\beta}.
\end{equation}
The new first column must contain $1,\ldots,l$ in that order,
since there are $l$ available symbols. Removing it subtracts one
occurrence of each symbol. Conversely, when we restore the column,
row $j$ can begin with $j$ because strict increase down columns
forces every entry of that row to be at least $j$.

For $\delta\vdash r$ and $1\le l\le r$ the hook count is
\begin{equation}\label{eq:hook}
             K_{\kappa_l(r),\delta}=
                \binom{\ell(\delta)-1}{l-1}.
\end{equation}
The top left entry is $1$. Choose the $l-1$ distinct symbols
below it out of $2,\ldots,\ell(\delta)$ and place them in increasing
order. The rest of the first row is then forced. In particular
a hook of length $l$ has Kostka number one at every weight of
length $l$ and zero at every shorter weight.

Finally, Kostka numbers are monotone in the weight under dominance
\cite[Prop.~1.2]{Fayers}. Thus
\begin{equation}\label{eq:mono}
 \nu\unrhd\rho\quad\Longrightarrow\quad
 K_{\alpha,\nu}\le K_{\alpha,\rho}\quad\Longrightarrow\quad
 [s_{\alpha'}](e_\rho-e_\nu)\ge0 .
\end{equation}
On our trees one can see the positivity directly. For integers
$u\ge v+2$ and $v\ge0$, dual Jacobi--Trudi
\cite[I, (3.5)]{Macdonald} gives
\[
          e_{u-1}e_{v+1}-e_u e_v
                =s_{(2^{v+1},1^{u-v-2})}.
\]
Multiplication by the remaining elementary factors preserves Schur
positivity by Pieri. Each move from a chain vertex to its parent
is a sequence of these balancing operations on padded parts.
They remain balancing operations after a common column is added.

\subsection{Two bases from the forest}

We now use global positions $i=1,\ldots,N$. Write $\parnt(i)$ for
the parent index of a nonroot vertex $\mii i$. Let $\cA_i$ consist
of $\mii i$ and all its descendants, and put $\eps_i=1$ at a root
and $\eps_i=-1$ elsewhere. Define
\begin{equation}\label{eq:bases}
 g_i=
 \begin{cases}
 e_{\mii i},&i\text{ a root},\\
 e_{\mii{\parnt(i)}}-e_{\mii i},&i\text{ a nonroot},
 \end{cases}
 \qquad
 q_i=\eps_i\,\omega\left(\sum_{\nu\in\cA_i}m_\nu\right).
\end{equation}
At a root the parent's contribution is by convention zero.
The functions $g_i$ are Schur-positive by Lemma~\ref{lem:parents}
and \eqref{eq:mono}. They form a basis since the change of basis
from the elementary products is triangular with diagonal $\eps_i$.

\begin{lemma}\label{lem:dual}
The bases in \eqref{eq:bases} are dual for the Hall inner product.
For each $f\in\Lambda_n$,
\[
  f=\sum_i\ip{f}{q_i}g_i=\sum_i\ip{f}{g_i}q_i .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:omega}, $\ip{q_i}{g_j}$ equals $\eps_i\eps_j$ times
\[
 \one_{\{\mii j\in\cA_i\}}-
 \one_{\{\mii{\parnt(j)}\in\cA_i\}},
\]
where $\one$ denotes an indicator and the second term is zero at
a root. A strict descendant of $i$ has its parent in $\cA_i$,
and a vertex outside $\cA_i$ cannot have its parent inside.
The difference is therefore zero except for $j=i$, when it is
one and $\eps_i\eps_j=1$.
\end{proof}

Define the two matrices
\begin{equation}\label{eq:LU}
 L_{ij}=\ip{s_{\lii i}}{g_j},\qquad U_{ij}=\ip{q_i}{p_{\mii j}}.
\end{equation}
Thus $L$ records the Schur coefficients of $g_j$ in its $j$-th
column, and $U$ records the $g$-coefficients of $p_{\mii j}$.
Consequently
\[
         p_{\mii j}=\sum_a U_{aj}g_a,\qquad T=LU .
\]

\subsection{Why the row order works}

The key point is that a parent and its child have identical Kostka
numbers on all rows preceding the child's paired row. On the paired
row the difference is exactly one.

\begin{lemma}[Kostka differences]\label{lem:diff}
Write $(\delta_i,\tau_i)$ for the pairs of $\cO(r,k)$ in local
order and $P_j$ for the parent of $\delta_j$ in the local tree
when $j>1$. Form the matrix $V$ with entries
\[
 V_{i1}=K_{\tau_i,B(r,k)},\qquad
 V_{ij}=K_{\tau_i,P_j}-K_{\tau_i,\delta_j}\quad(j>1).
\]
Then $V$ is unit lower triangular, that is, its diagonal entries
are one and all entries above the diagonal are zero.
\end{lemma}
\begin{proof}
Induct on $r$. The one-vertex cases give $(1)$. Otherwise the first
row has shape $(r)$, whose Kostka numbers are all one. It follows
that $V_{11}=1$ and $V_{1j}=0$ for $j>1$. Fix a step $l$ of
Lemma~\ref{lem:list}.

\emph{The first column of this step.}
The parent is $B(r,l)$ and the child is $B(r,l-1)$, of lengths
$l$ and $l-1$ respectively. All earlier rows except the initial row
have length greater than $l$, so both Kostka numbers vanish there.
The paired row has shape $\kappa_l(r)$. By \eqref{eq:hook} its
two Kostka numbers are $1$ and $0$ in that order.

\emph{The lifted columns of this step.}
Each such column corresponds to an edge of the tree on
$\cP(r-l,l)$. Both endpoints after lifting have length $l$.
Rows of length greater than $l$ again give zero, and the row
$\kappa_l(r)$ gives $1-1=0$. It remains to consider the lifted rows
in this step. If the row is $L_l(b)$ and the two endpoints of the
edge before lifting are $P,a$, then \eqref{eq:column} gives
\[
 K_{L_l(b),L_l(P)}-K_{L_l(b),L_l(a)}=K_{b,P}-K_{b,a}.
\]
The lifted rows and columns occur in the order of the smaller
matrix with its first row and column removed. The formula still
uses $P$ when $P$ is the smaller root. Hence the induction hypothesis
gives every remaining diagonal entry and every required zero.
\end{proof}

This also describes elimination on the full local Kostka matrix.
Set $A_{ij}=K_{\tau_i,\delta_j}$ and let $H_{ji}$ indicate that
$\delta_j$ is in the subtree rooted at $\delta_i$, including its
root. Put $E=\diag(1,-1,\ldots,-1)$. Then
\begin{equation}\label{eq:KLU}
                           A=VEH\tr .
\end{equation}
Indeed, column $j$ of the right side sums the signed columns of
$V$ along the path from the root to $\delta_j$. The differences
telescope to $K_{\tau_i,\delta_j}$ in row $i$. Since parents precede
children, $H$ is unit lower triangular. Thus the upper triangular
factor in \eqref{eq:KLU} has pivots $1,-1,\ldots,-1$.

\begin{prop}[LU factorization]\label{prop:LU}
In $T=LU$ the matrix $L$ is integral, entrywise nonnegative and
unit lower triangular. The matrix $U$ is integral and upper
triangular, and every nonzero entry in row $i$ has the sign of
\begin{equation}\label{eq:pivot}
           U_{ii}=\eps_i(-1)^{n-\ell(\mii i)}b_{\mii i}.
\end{equation}
\end{prop}
\begin{proof}
If $\mii j$ has length $k$, then every elementary product in
$g_j$ has $k$ factors. By \eqref{eq:kostka} its coefficient at
$s_\lambda$ vanishes when $\lambda_1>k$, since $\lambda'$ then
has more than $k$ rows. This proves the zeros of $L$ above the
diagonal blocks. Within a block, \eqref{eq:pair} and
\eqref{eq:column} give
\[
 [s_{(k,\tau')}]e_{L_k(\delta)}
   =K_{L_k(\tau),L_k(\delta)}=K_{\tau,\delta}.
\]
Hence the diagonal block is the matrix $V$ of Lemma~\ref{lem:diff}.
Schur positivity of the $g_j$ proves the other assertions about $L$.

For $U$, apply \eqref{eq:omega} and \eqref{eq:coeff} to obtain
\begin{equation}\label{eq:u}
       U_{ij}=\eps_i\sum_{\nu\in\cA_i}c_{\nu,\mii j}.
\end{equation}
All $\nu$ in this sum have the same length as $\mii i$, so the
nonzero terms have a common sign. If $\ell(\mii i)<\ell(\mii j)$
there is no refinement. At equal lengths the only possible term is
$\nu=\mii j$, which can enter the sum only when $i\le j$ by
Lemma~\ref{lem:parents}. The diagonal is now \eqref{eq:diagonal}.
\end{proof}

\begin{cor}[Recovering the partition forest]\label{cor:forest}
The ordered character table determines the partition forest uniquely.
For positions $i,j$ in the same $k$-block,
\begin{equation}\label{eq:ancestor}
 \frac{|U_{ij}|}{|U_{jj}|}=
 \begin{cases}
  1,&\text{if $i$ lies on the path from the root to $j$,}\\
  0,&\text{otherwise.}
 \end{cases}
\end{equation}
In particular, for each nonroot $j$,
\[
 \parnt(j)=\max\{i<j:\ell(\mii i)=\ell(\mii j),\ U_{ij}\ne0\}.
\]
The set on the right is empty precisely when $j$ is a root.
\end{cor}
\begin{proof}
In \eqref{eq:u} the only possible contribution at equal lengths is
$c_{\mii j,\mii j}=(-1)^{n-k}b_{\mii j}$. It occurs precisely when
$\mii j\in\cA_i$, which proves \eqref{eq:ancestor} by \eqref{eq:pivot}.
By Lemma~\ref{lem:parents} the indices increase along the path from
the root to $j$, so the parent of $j$ has the largest index among
the proper ancestors of $j$. Finally, if $T=LU=\widetilde L\widetilde U$
are two LU factorizations with unit lower triangular factors, then
$L^{-1}\widetilde L=U\widetilde U^{-1}$
is both unit lower triangular and upper triangular, hence the identity.
Thus $U$, and with it every parent, is determined by $T$.
\end{proof}

For example, in the local numbering of Example~\ref{ex:tree}, column~$7$
of the diagonal block has nonzero entries in rows $1,2,7$. Thus $7$
has parent $2$ and grandparent $1$.

The matrix in \eqref{eq:ancestor} is the zeta matrix $H\tr$ of the
ancestor order in \eqref{eq:KLU}. If $B_{ij}$ is $1$ when $i$ is the
parent of $j$ and $0$ otherwise, then $H\tr=I+B+B^2+\cdots$, since
there is at most one directed path between any two vertices. Thus
$(H\tr)^{-1}=I-B$ is the M\"obius matrix of this order
\cite[Lemma~8.3]{GodsilMobius}. In particular, $V=A(I-B)E$ in
\eqref{eq:KLU}. Lemma~\ref{lem:diff} shows why these signed M\"obius
differences of Kostka columns give a unit lower triangular matrix.

\section{The inverse after a deletion}\label{sec:inverse}

\subsection{Recovering the rows of the inverse}

Fix $0\le t<N$ and let $J=\{t+1,\ldots,N\}$ index the retained
pairs. For a class $\mu\vdash n$ put
\begin{equation}\label{eq:R}
 R_{t,\mu}=p_\mu-\sum_{a=1}^t q_a(\mu)g_a
          =\sum_{a\in J} q_a(\mu)g_a .
\end{equation}
The second equality is Lemma~\ref{lem:dual}. This remainder has
the two properties needed for the correction of a column.
First, $R_{t,\mu}$ has zero coefficient at each deleted Schur
function because $L$ is lower triangular. Second, $p_\mu-R_{t,\mu}$
belongs to the span of the deleted power sums because
\[
 \operatorname{span}\{g_1,\ldots,g_t\}
     =\operatorname{span}\{p_{\mii1},\ldots,p_{\mii t}\}.
\]
Indeed, $U$ is upper triangular with nonzero diagonal. Both spans
are zero at $t=0$.

\begin{prop}[Inverse entries]\label{prop:inverse}
Every $T_t$ is nonsingular, and for $i,j\in J$ we have
\begin{equation}\label{eq:inverse}
       (T_t^{-1})_{\mii i,\lii j}
           =\frac{[s_{\lii j}]R_{t,\mii i}}{z_{\mii i}} .
\end{equation}
\end{prop}
\begin{proof}
For $i,h\in J$, multiplication of the proposed numerator row by
column $h$ of $T_t$ gives
\begin{align*}
 \sum_{j\in J}\bigl([s_{\lii j}]R_{t,\mii i}\bigr)
                \chi^{\lii j}(\mii h)
   &=\ip{R_{t,\mii i}}{p_{\mii h}}\\
   &=\ip{p_{\mii i}}{p_{\mii h}}
     =z_{\mii i}\delta_{ih}.
\end{align*}
The first equality uses \eqref{eq:frob} and the vanishing of the
deleted Schur coefficients. The second uses orthogonality of the
deleted power sums to $p_{\mii h}$. Division by $z_{\mii i}$
therefore gives a left inverse of a square matrix.
\end{proof}

For $t=1$ the deleted class is $(1^n)$, which forms a singleton
block. We have $g_1=e_1^n=p_1^n$ and
$q_1=\omega m_{(1^n)}=\omega e_n=h_n=s_{(n)}$. Thus
$q_1(\mu)=1$ and \eqref{eq:inverse} specializes to \eqref{eq:first}.

\subsection{A cut inside a block}

Suppose $1\le t<N$ and let $k=\ell(\mii t)$. All vertices of
length greater than $k$ have been deleted, and none of smaller
length has been deleted. The deleted vertices in each tree contain
the path from any of their members to the root. For a surviving
class $\nu$ of length $k$, denote by $\rho_t(\nu)$ the last deleted
vertex on the path from the root to $\nu$. This is defined since
the root of the $k$-block was deleted first in that block.

\begin{lemma}\label{lem:remainder}
For each $\mu\vdash n$,
\begin{equation}\label{eq:rem}
 R_{t,\mu}=\Pi_{k-1}(p_\mu)
      +\sum_{\substack{\nu\text{ surviving}\\ \ell(\nu)=k}}
              c_{\nu\mu}\bigl(e_\nu-e_{\rho_t(\nu)}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Apply the linear operation in \eqref{eq:R} to a single product
$e_\nu$. The coefficient $\ip{e_\nu}{q_a}$ is $\eps_a$ if
$\nu\in\cA_a$ and zero otherwise. Thus the subtracted terms come
from the deleted part of the path to $\nu$. Each contributes
\[
 \eps_a g_a=
 \begin{cases}
    e_{\mii a},&a\text{ a root},\\
    e_{\mii a}-e_{\mii{\parnt(a)}},&\text{otherwise}.
 \end{cases}
\]
The sum along this initial path is the elementary product at its
last vertex, or zero if the path contains no deleted vertex.
For deleted $\nu$ it removes $e_\nu$ altogether. For lengths below
$k$ it leaves $e_\nu$ unchanged. The remaining case gives the
difference in \eqref{eq:rem}. Now sum with weights $c_{\nu\mu}$.
\end{proof}

For example, at the cut in Example~\ref{ex:tree}, the terms indexed
by $(6,2,2)$ and $(7,2,1)$ are corrected in different ways. The
first product becomes $e_{(6,2,2)}-e_{(4,3,3)}$ and the second
becomes $e_{(7,2,1)}-e_{(5,4,1)}$. When a whole block has been
deleted, the sum in \eqref{eq:rem} is empty.

\begin{proof}[Proof of Theorem~\ref{thm:sign}]
Nonsingularity follows from Proposition~\ref{prop:inverse}.
For $t\ge1$, substituting \eqref{eq:coeff} in \eqref{eq:rem} gives
\begin{align*}
 (-1)^{n-k+1} R_{t,\mu}
    ={}&(-1)^{n-k+1}\Pi_{k-1}(p_\mu)\\
      &+\sum_{\substack{\nu\text{ surviving}\\\ell(\nu)=k}}
        w_{\nu\mu}\bigl(e_{\rho_t(\nu)}-e_\nu\bigr).
\end{align*}
The first term is Schur-positive by Theorem~\ref{thm:trunc} with
$d=k-1$. Each surviving $\nu$ dominates its ancestor $\rho_t(\nu)$
by Lemma~\ref{lem:parents}. Thus the differences on the second line
are Schur-positive by \eqref{eq:mono}, and $w_{\nu\mu}\ge0$.
The assertion follows from \eqref{eq:inverse} because all centralizer
orders are positive.
\end{proof}

\begin{cor}[An entry formula]\label{cor:entry}
Let $1\le t<N$, $k=\ell(\mii t)$ and $M=n-k+1$. For a standard
tableau $A$ and a cycle type $\mu$, write $F_M(A,\mu)$ for the sum
of \eqref{eq:marks} over the admissible sets $H$, with $D$ the internal
descents of $A$ in the blocks of $\mu$. Set $F_M(A,\mu)=0$ if
$X=|D|<M$. For each remaining class $\mu$ and character label $\lambda$,
\begin{align*}
 (-1)^M z_\mu(T_t^{-1})_{\mu,\lambda}
   ={}&\sum_{A\text{ of shape }\lambda} F_M(A,\mu)\\
     &+\sum_{\substack{\nu\text{ surviving}\\\ell(\nu)=k}}
       w_{\nu\mu}\bigl(K_{\lambda',\rho_t(\nu)}-K_{\lambda',\nu}\bigr).
\end{align*}
Each summand is a nonnegative integer.
\end{cor}
\begin{proof}
Take the Schur coefficient at $s_\lambda$ in the signed remainder
above, using the count in the proof of Theorem~\ref{thm:trunc}
and the identity \eqref{eq:kostka}.
\end{proof}

\section{Inverse factors and integral consequences}\label{sec:consequences}

\subsection{The factors individually}

The change of basis in Lemma~\ref{lem:dual} gives
$s_{\lii i}=\sum_a L_{ia}q_a$. Solving for the $q_i$ and using
\eqref{eq:omega}, we obtain
\begin{equation}\label{eq:linv}
 (L^{-1})_{ij}=\ip{q_i}{s_{\lii j}}
          =\eps_i\sum_{\nu\in\cA_i}[h_\nu]s_{(\lii j)'} .
\end{equation}
Here $\ip{m_\nu}{f}=[h_\nu]f$ by duality. These are inverse
Kostka coefficients since $h_\nu=\sum_\alpha K_{\alpha,\nu}s_\alpha$.
They can be evaluated by expanding Jacobi--Trudi or by the signed
rim hook tabloid formula of Eğecioğlu and Remmel \cite{ER}.

For the other factor, let $S_\nu=S_{\nu_1}\times\cdots\times
S_{\nu_{\ell(\nu)}}$ be the Young subgroup preserving an ordered
decomposition of $\{1,\ldots,n\}$ into blocks of the indicated sizes
\cite[\S\S1.3, 2.2]{JK}. The permutation character
$\xi^\nu=\Ind_{S_\nu}^{S_n}\one$ counts the ordered decompositions
fixed by a given permutation. Here $\Ind$ denotes induction and
$\one$ denotes the trivial character of the subgroup. Under the
characteristic map $\xi^\nu$ corresponds to $h_\nu$
\cite[I, p.~114]{Macdonald}. For the relationship between the
permutation characters, the Kostka matrix and the character table,
see also Idei and Oda \cite{IO}.

By \eqref{eq:omega} we have
$e_\nu(\mu)=(-1)^{n-\ell(\mu)}\xi^\nu(\mu)$. Put
\[
 \eta_j=
 \begin{cases}
  \xi^{\mii j},&j\text{ a root},\\
  \xi^{\mii{\parnt(j)}}-\xi^{\mii j},&j\text{ a nonroot}.
 \end{cases}
\]
Since $U^{-1}=T^{-1}L=Z^{-1}T\tr L$, equations \eqref{eq:frob}
and \eqref{eq:LU} yield
\begin{equation}\label{eq:uinv}
 (U^{-1})_{ij}=\frac{g_j(\mii i)}{z_{\mii i}}
       =\frac{(-1)^{n-\ell(\mii i)}}{z_{\mii i}}\,\eta_j(\mii i).
\end{equation}

\subsection{Leading and trailing determinants}

For an index set $I$, let $T_{II}$ denote the submatrix on the
positions $I$ in both orders, retaining the original relative
order. Use the same convention for $L,U,Z$.

\begin{cor}\label{cor:det}
Let $I=\{1,\ldots,t\}$ and $J=\{t+1,\ldots,N\}$. Put
$\sigma_i=\eps_i(-1)^{n-\ell(\mii i)}$. Then
\[
        \det T_{II}=\prod_{i\in I}\sigma_i b_{\mii i},
        \qquad
        \det T_t=\prod_{i\in J}\sigma_i a_{\mii i}.
\]
These formulas include $t=0,N$ with empty determinant one.
\end{cor}
\begin{proof}
Triangularity gives $T_{II}=L_{II}U_{II}$ and the first formula
follows from \eqref{eq:pivot}. For the trailing matrix,
\eqref{eq:R} and \eqref{eq:inverse} give
\[
     (T_t^{-1})\tr=L_{JJ}U_{JJ}Z_{JJ}^{-1}.
\]
This is also the trailing block identity of Munemasa, Pasechnik and
Tanaka \cite[Lemma~1]{MPT} applied to $T$. Indeed,
$(T^{-1})_{JJ}=Z_{JJ}^{-1}T_t\tr$ by \eqref{eq:orth}, while
$T^{-1}=U^{-1}L^{-1}$ gives $(T^{-1})_{JJ}=U_{JJ}^{-1}L_{JJ}^{-1}$.
Taking determinants and using $z_\mu=a_\mu b_\mu$ gives the
second formula.
\end{proof}

The two evaluations of $|\det T|$ give
$\prod_{\mu\vdash n}a_\mu=\prod_{\mu\vdash n}b_\mu$.
At a cut that retains exactly the classes with at most $q$ parts,
the remaining row labels have first part at most $q$. Conjugating
these row labels multiplies each column $\mu$ by
$(-1)^{n-\ell(\mu)}$ by \eqref{eq:omega} and \eqref{eq:frob}.
Both index sets now consist of all partitions with at most $q$
parts. Up to changes of order and these column signs, the second
formula recovers \cite[Thm.~65, (5.114)]{Kratt}.

\subsection{An integral diagonal form}

Two integer matrices are \emph{integrally equivalent} if one can
be obtained from the other by multiplication on the left and right
by integer matrices of determinant $\pm1$. Such multipliers are
called \emph{unimodular}. The Smith normal form is the diagonal
representative with nonnegative entries, each dividing the next
\cite[\S2]{Smith}. The following diagonal form need not yet be in
divisibility order.

\begin{prop}\label{prop:smith}
For $0\le t<N$, the matrix $T_t$ is integrally equivalent to
$\diag(a_{\mii j}:j\in J)$, where $J=\{t+1,\ldots,N\}$.
In particular they have the same Smith normal form.
\end{prop}
\begin{proof}
We adapt the permutation-character argument of
Bessenrodt and Olsson \cite[Thm.~3.1]{BO}. Form the integer matrix
$F$ with $F_{ij}=e_{\mii j}(\mii i)$. Up to a sign depending only
on $i$, this counts ordered decompositions with block sizes $\mii j$
fixed by a permutation of type $\mii i$. Every block must be a union
of cycles. Thus a nonzero entry requires $\mii i$ to refine $\mii j$,
and equality of the lengths then forces $i=j$. Hence $F$ is upper
triangular.

Permuting blocks of equal size acts freely on the fixed ordered
decompositions because the blocks are nonempty and disjoint. This
proves divisibility of column $j$ by $a_{\mii j}$. On the diagonal
each block must be a single cycle, giving exactly $a_{\mii j}$
choices. Therefore $F_{JJ}=W\diag(a_{\mii j}:j\in J)$ with $W$
an upper triangular integer matrix of diagonal entries $\pm1$.

Let $D$ be the matrix of the $g_j$ in the ordered elementary basis,
so $D_{ij}=[e_{\mii i}]g_j$. It is upper triangular with diagonal
$\eps_j$. Evaluating each $g_j$ on the classes, first in the Schur
basis and then in the elementary basis, gives $T\tr L=FD$.
Put $I=\{1,\ldots,t\}$. Since $L_{IJ}=0$ and $F_{JI}=0$, the trailing block gives
\[
                  T_t\tr L_{JJ}=F_{JJ}D_{JJ}.
\]
Both $L_{JJ}$ and $D_{JJ}$ are unimodular. Substituting the
factorization of $F_{JJ}$ and transposing proves the claim.
\end{proof}

\subsection{The conjugacy class scheme}\label{sec:scheme}

The conjugacy class association scheme of $S_n$ has vertex set
$S_n$ and one relation for each $\mu$, consisting of the pairs
$(x,y)$ with $x^{-1}y\in\mathcal C_\mu$. Its adjacency matrices
represent multiplication by the class sums on $\mathbb C[S_n]$,
since each class is closed under inversion. Its first eigenmatrix $P$
lists the eigenvalues of the adjacency matrices of these relations
on their common eigenspaces \cite[\S\S3.3, 11.11--11.12]{GM}.
To see \eqref{eq:scheme}, observe that the sum of the elements of
$\mathcal C_\mu$ is central and hence acts by a scalar on the
irreducible module labelled by $\lambda$. Its trace is
$|\mathcal C_\mu|\chi^\lambda(\mu)$. Dividing by the dimension
$\chi^\lambda(1^n)$ gives the required scalar.

\begin{cor}
Order $P$ as in Theorem~\ref{thm:sign}, and let $P_t$ be its trailing
submatrix after $t$ deletions. For $1\le t<N$,
$(-1)^{n-\ell(\mii t)+1}P_t^{-1}$ is entrywise nonnegative.
\end{cor}
\begin{proof}
Each $P_t$ is obtained from $T_t$ by positive diagonal scalings of
rows and columns. Inverting reverses and reciprocates the two
scalings, preserving all entry signs.
\end{proof}

\section{Computational checks}\label{sec:checks}

The accompanying program \texttt{check\_signs.py}, which can be found
in the \href{https://github.com/dimpase/sntable}{GitHub repository}, uses exact integer
and rational arithmetic. We computed the character values by the
Murnaghan--Nakayama rule \cite[\S2.4]{JK}. For a cycle of length
$a$ the rule sums over removals of $a$ boxes that leave a Young
diagram. The removed boxes must be connected along edges and
contain no $2\times2$ square. A removal meeting $h$ rows contributes
$(-1)^{h-1}$ times the character value for the remaining diagram
and cycles, with value one for the empty diagram and no cycles.

We checked column orthogonality. To test all deletions independently
of the forest construction, we started with $W_0=n!Z^{-1}T\tr$. If
$W_t=n!T_t^{-1}$, write
\[
 W_t=\begin{pmatrix}\beta&r\\ c&D\end{pmatrix},
 \qquad W_{t+1}=D-\frac{cr}{\beta}.
\]
Here $r$ and $c$ are a row and a column. The update follows by
eliminating $c$ in the product $W_tT_t=n!I$. At each step we
checked that $\beta\ne0$ and that the divisions were exact.
This calculation makes no use of the predicted sign.

The table gives the largest $n$ checked in each test, starting at
$n=1$. The tests of the inverse factors used Jacobi--Trudi for
$L^{-1}$ and direct allocation of cycles to blocks for $U^{-1}$.
The two tableau counts were compared with a separate calculation
using Newton coefficients and Kostka numbers.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Test & Largest $n$\\
\midrule
Recursive order, diagram rule and inverse, colex pairing, dominance & 25\\
Orthogonality, all deletions, triangular factors and determinant ratios & 16\\
Permutation characters in \eqref{eq:uinv} and column divisibilities & 12\\
Remainders in \eqref{eq:rem} for all retained row and column pairs & 9\\
Inverse Kostka calculation in \eqref{eq:linv} & 8\\
Marked and averaged tableau formulas for all shapes, types and cutoffs & 8\\
\bottomrule
\end{tabular}
\end{center}
These finite checks are independent of the proofs.

\clearpage
\printbibliography
\end{document}